\RequirePackage{fix-cm}
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb}

\usepackage[scaled=.93]{helvet}
\usepackage{microtype}
\usepackage[left=25.5mm,right=25.5mm,top=24.5mm,bottom=24mm,headheight=22pt,headsep=18pt,footskip=31pt]{geometry}
\usepackage{booktabs,array,tabularx,fancyhdr,tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage{hyperref}
\definecolor{ink}{HTML}{182638}
\definecolor{blue}{HTML}{24525C}
\definecolor{accent}{HTML}{A23B28}
\definecolor{slate}{HTML}{46596A}
\definecolor{rulecol}{HTML}{ADBBC6}
\definecolor{wash}{HTML}{EBF4F2}
\hypersetup{colorlinks=true,linkcolor=blue,urlcolor=blue,citecolor=blue,
pdftitle={Structural Dependency Theory of Mathematical Properties: What Can We Infer, and What Can We Prove?},pdfauthor={Yangcheng Li},
pdfsubject={A research survey of the monograph, v1.144},
pdfkeywords={closure systems, Horn implications, finite fields, group actions, proof complexity},
pdfdisplaydoctitle=true,bookmarksopen=true,pdfstartview=FitH}
\newcommand{\site}{https://liyc-math.github.io/structural-dependency.html?edition=r000001-d7f7c4f3b555}
\newcommand{\ed}{https://liyc-math.github.io/structural-dependency/r000001-d7f7c4f3b555}
\newcommand{\vol}[3]{\href{\ed/volume-#1.pdf\#page=#2}{#3}}
\newcommand{\bk}[2]{\href{\ed/monograph.pdf\#page=#1}{#2}}
\newcommand{\ov}[2]{\href{\ed/overview.pdf\#page=#1}{#2}}
\newcommand{\gd}[2]{\href{\ed/guide.pdf\#page=#1}{#2}}
\makeatletter
\renewcommand{\@biblabel}[1]{\sffamily\bfseries\color{accent}[#1]}
\makeatother
\newcommand{\pg}[2]{\hyperlink{sec-#1}{#2}}
\newcommand{\atp}[1]{\pg{#1}{p.~\pageref*{p-#1}}}
\newcommand{\smalltype}{\sffamily\fontsize{9.4}{11.9}\selectfont}
\newcommand{\caps}[1]{{\sffamily\bfseries\fontsize{9}{11}\selectfont\textls[82]{#1}}}
\newcommand{\head}[3]{\clearpage\pdfbookmark[0]{#2}{#1}\hypertarget{sec-#1}{}\label{p-#1}%
 {\color{accent}\caps{#3}\par}\vspace{2pt}%
 {\color{ink}\fontsize{20.4}{23.9}\selectfont\bfseries #2\par}\vspace{3pt}}
\newcommand{\sub}[1]{\par\addvspace{9pt}{\sffamily\bfseries\fontsize{12.9}{15.5}\selectfont\color{blue}#1\par}\nobreak\vspace{-1pt}}
\newcommand{\foot}[1]{\par\vfill\noindent{\color{rulecol}\rule{\linewidth}{.5pt}}\par\nobreak\vspace{-2.8pt}{\smalltype\color{slate}#1\par}}
\newcommand{\key}[1]{\par\addvspace{6pt}\begingroup\setlength{\fboxsep}{9pt}
\noindent\colorbox{wash}{\parbox{\dimexpr\linewidth-2\fboxsep\relax}{\color{ink}\fontsize{11.1}{14.5}\selectfont #1}}\par\endgroup\addvspace{6pt}}
\newcommand{\sep}{\enspace{\color{rulecol}\textbar}\enspace}
\newcommand{\smalltab}{\smalltype\renewcommand{\arraystretch}{1.2}}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\renewcommand{\headrule}{\hbox to\headwidth{\color{rulecol}\leaders\hrule height .48pt\hfill}}
\AtBeginDocument{\color{ink}\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{6pt}\setlength{\abovedisplayshortskip}{3pt}\setlength{\belowdisplayshortskip}{4pt}}
\title{Structural Dependency Theory of Mathematical Properties: What Can We Infer, and What Can We Prove?}
\author{Yangcheng Li}
\date{2 January 2027}
\renewenvironment{abstract}{\par\noindent\textbf{Abstract.}\enspace\ignorespaces}{\par}
\begin{document}
\pdfbookmark[0]{Title and abstract}{start}\hypertarget{sec-start}{}\label{p-start}
{\fontsize{25.6}{28.4}\selectfont\bfseries Structural Dependency Theory\\of Mathematical Properties\par}
{\sffamily\bfseries\fontsize{14}{17}\selectfont\color{blue}What Can We Infer, and What Can We Prove?\par}
\vspace{2pt}
{\sffamily\bfseries\fontsize{12.3}{14.6}\selectfont Yangcheng Li\par}
\vspace{-4.5pt}
{\sffamily\fontsize{10}{12}\selectfont\color{slate}School of Mathematical Sciences, South China Normal University\enspace$\cdot$\enspace\href{mailto:liyc@m.scnu.edu.cn}{liyc@m.scnu.edu.cn}\par}
\vspace{3pt}

\begin{abstract}
Which implications can we infer from observations of a mathematical structure, and how much does it cost to prove them? This survey follows two rules with two premises each through a lattice of closures and a tower of finite fields. On the five visible labels, generating all and only the common implications requires a rule with four premises. For mixtures of uniform subgroup laws, the exact distribution of a pair of draws can determine whether violations occur. Computing their probability can require arbitrarily long batches. We also study proofs in which auxiliary properties must be defined by polynomial equations. In a rank-four example with at most three premises per rule and auxiliary equations of degree at most two, adjoining $\sqrt2$ to $\mathbb Q$ raises the minimum number of auxiliary labels from one to two while preserving every visible rank.
\end{abstract}

\sub{Which rule holds in both models?}
Consider two rule books on the same five labels $a,b,c,d,z$. Book I has the sole rule $ab\to z$. Book II has the sole rule $cd\to z$. Juxtaposition means that all named premises are present.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,every node/.style={font=\small}]
\node at (-4.15,.53) {Book I};
\node at (-4.15,-.53) {Book II};
\foreach \y/\s in {.53/{a,b},-.53/{c,d}}{
 \node[fill=wash,minimum width=38pt,minimum height=18pt] at (-2.56,\y) {$\s$};
 \draw[->,blue,thick] (-1.86,\y)--(-.96,\y);
 \node[blue] at (-.7,\y) {$z$};}
\draw[rulecol] (.1,-.96)--(.1,.96);
\node[font=\small\sffamily\bfseries,accent] at (2.65,.48) {Valid in both books};
\node[font=\large] at (2.65,-.38) {$a,b,c,d\ \longrightarrow\ z$};
\end{tikzpicture}
\end{center}

All four labels together force $z$ in either book. Removing any one of them defeats one of the proofs. Using only these five labels, can we derive $z$ from $a,b,c,d$ by a chain of shorter rules valid in both books?

\key{No. From any proper subset of $\{a,b,c,d\}$ there is no common first step that adds a new label. Each book separately has width two. Their common table has width four.}

{\smalltype\color{slate}\textbf{Keywords}\enspace Closure systems, Horn implications, finite fields, group actions, proof complexity.\par
\textbf{2020 Mathematics Subject Classification}\enspace Primary 06A15. Secondary 03F20, 05B35, 14G15.\par}

\foot{\textbf{Research survey}\enspace Based on Yangcheng Li's \href{\site}{research edition 1.144} \cite{Book}. See the \pg{map}{reading paths} and \pg{atlas}{source guide}.}

\fontsize{11.65}{14.45}\selectfont
\head{map}{What does an implication table record?}{01\quad RESEARCH PROGRAM}
A table records which sets of properties force which other properties. An implication may express a span condition, a polynomial identity or a subgroup containment. In every case a single object satisfying the premises and violating the conclusion refutes the rule. What information about the original objects survives in the table?

\sub{From a structure to a table and back}
For a family of vectors, one vector lies in the span of others exactly when every linear functional vanishing on those others also vanishes on it. Basis extension gives a separating functional when span membership fails. The table thus records linear dependence and can admit many coordinate representations.

Classical work on implication bases \cite{GD,ANR} starts with a fixed closure. Here an observation may leave several closures possible. Even a known closure can have representations with very different proof costs. On \atp{gains} we fix the table and vary only the coefficients.

\sub{Reading paths}
\begingroup\smalltab\renewcommand{\arraystretch}{1.4}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.245\linewidth}YY@{}}
\toprule
\textbf{Question}&\textbf{First calculation}&\textbf{Where it leads}\\\midrule
\pg{profiles}{What must occur?}&Indispensable profiles and nested tables, pp.~\pg{profiles}{3}--\pg{diamond}{4}&Which short rules remain sound, p.~\pg{width}{5}\\
\pg{score}{What can be observed?}&A three-state channel and a field tower, pp.~\pg{score}{6}--\pg{frobenius}{8}&Counts, residues and subgroup mixtures, pp.~\pg{observe}{9}--\pg{decisions}{14}\\
\pg{proof}{What can be proved?}&Admissible auxiliary labels, pp.~\pg{proof}{15}--\pg{redesign}{17}&Resource bounds and arithmetic changes of cost, pp.~\pg{gains}{18}--\pg{obstruction}{21}\\
\pg{selection}{What can be selected?}&One proof for each record, p.~\pg{selection}{22}&Guide to the eight volumes and related work, pp.~\pg{atlas}{23}--\pg{references}{24}\\
\bottomrule
\end{tabularx}\par\endgroup

\sub{A distinction that matters throughout}
Any visible label may be supplied as an input. An auxiliary label is unavailable at the start. Its meaning must be admissible in the model, and a rule must produce it before another rule can use it. Width bounds depend on this choice of language.

\foot{\textbf{Scope}\enspace Numbered results are cited from \cite{Book}. The example on \atp{diamond} and the channel calculation on \atp{score} are worked out here. Open questions refer to the cited edition.}

\head{profiles}{Which counterexamples are indispensable?}{02\quad REPRESENTATION}
Fix a finite alphabet $P$. Each object determines its \emph{profile} $A\subseteq P$ of true properties. For the family $\Sigma$ of occurring profiles set
\[
 c_\Sigma(S)=\bigcap_{\substack{A\in\Sigma\\ S\subseteq A}} A ,
 \qquad \bigcap\varnothing=P.
\]
Then $S\to u$ holds exactly when $u\in c_\Sigma(S)$. Even if no object satisfies $S$, the formula gives the correct answer by vacuous truth. This is a closure operator. Adding premises can only enlarge the result, every premise is retained, and applying the operator twice gives the same result. Its fixed sets form a family $L(c_\Sigma)$ closed under intersections.

\sub{The inverse problem for one table}
A proper closed set $A$ is meet-irreducible if $A=B\cap C$ for closed sets implies $A=B$ or $A=C$. Write $\operatorname{MI}(c)$ for these sets. For any closure operator $c$ on $P$, the criterion on \bk{25}{p.~25 of the monograph} gives
\key{\[
 c_\Sigma=c\quad\Longleftrightarrow\quad
 \operatorname{MI}(c)\subseteq\Sigma\subseteq L(c).
\]}
Each occurring profile is closed. Express a proper meet-irreducible as the intersection of the profiles containing it. Finiteness forces one of the profiles to be that set itself. Conversely, split a reducible proper closed set into two strictly larger closed sets and repeat. The process terminates, expressing every closed set as an intersection of indispensable profiles. This proves both directions.

\sub{The six profiles of Book I}
Take $P=\{a,b,c,d,z\}$. A maximal closed set missing a label $x\ne z$ is $P\setminus\{x\}$. A maximal closed set missing $z$ must omit exactly one of $a,b$ and contain both $c,d$. Hence the two further profiles are $bcd$ and $acd$. These six suffice. Indeed, every proper meet-irreducible is maximal among closed sets omitting some label, chosen in its unique immediate successor but outside it.

\foot{\textbf{Volume I}\enspace See the \bk{24}{profile construction} and \bk{25}{inverse criterion}. Counting distinct profiles discards multiplicities. Copies of an existing profile leave the closure unchanged.}

\head{diamond}{Four tables and twelve profiles}{03\quad A NESTED REALIZATION}
Order closures by pointwise inclusion. Let $c_1,c_2$ be the two opening tables, $c_0$ their meet and $c_3$ their join. Thus $c_0$ retains only common implications, and $c_3$ uses both rules. Suppose that as the closure grows, the profile families must shrink by inclusion.

\begin{center}
\begin{tikzpicture}[x=1cm,y=.91cm,font=\small]
\draw[blue,thick] (0,0)--(-2,1.1)--(0,2.2)--(2,1.1)--cycle;
\foreach \x/\y/\i/\n in {0/0/0/12,-2/1.1/1/10,2/1.1/2/10,0/2.2/3/8}{
 \node[draw=blue,fill=wash,minimum width=42pt,inner sep=4pt]at(\x,\y){$c_{\i}$\enspace\textbf{\n}};}
\node[anchor=west,align=left,text=slate]at(3.14,1.1){Upward edges add valid rules.\\Bold numbers give the least\\nested profile counts.};
\end{tikzpicture}
\end{center}
All four tables require the four profiles $P\setminus\{x\}$ with $x\ne z$. It remains to list the maximal profiles omitting $z$.
\[
\begin{array}{c|l|c}
  &\text{indispensable profiles missing }z&|\operatorname{MI}|\\\hline
 c_3 & ac,\ ad,\ bc,\ bd &8\\
 c_1 & acd,\ bcd &6\\
 c_2 & abc,\ abd &6\\
 c_0 & abc,\ abd,\ acd,\ bcd &8
\end{array}
\]
At $c_1$ we need the six profiles from \atp{profiles} and the four pairs from $c_3$. At $c_0$ the two intermediate lists pool to twelve profiles. The profiles forced by nesting can be redundant for the local table.

\sub{The general reason}
For any poset of environments with $e\le f$ implying $c_e\le c_f$, the unique pointwise least family satisfying $\Sigma_f\subseteq\Sigma_e$ and realizing all tables is
\[
              \Sigma_e^{\min}=\bigcup_{f\ge e}\operatorname{MI}(c_f).
\]
Each indicated profile is compulsory. Each is also $c_e$-closed because $c_e\le c_f$. The inverse criterion now proves sufficiency.

\foot{\textbf{Volume I}\enspace \bk{25}{Theorem 2.2}. We realize all four tables by points of one scheme on \atp{fields}. This adds a restriction on which profiles may appear together.}

\head{width}{How expensive is a common rule?}{04\quad VISIBLE WIDTH}
A rule $S\to u$ has width $|S|$. Starting at the given premises, repeatedly adjoin heads of applicable rules until no new label appears. Let $w(c)$ be the smallest maximum width of a list generating $c$ with visible labels alone. Write $[c]_k$ for the closure generated by all valid rules of width at most $k$.

\sub{The best uniform consequence}
Suppose a record $y$ leaves a nonempty set of models $F_y$ possible. Their common closure is $m_y(S)=\bigcap_{e\in F_y}c_e(S)$. Pooling their profiles proves this identity directly. By \bk{26}{Theorem 2.4}, $[m_y]_k$ is the greatest closure obtainable by a single uniformly sound list of visible rules of width at most $k$. Every such list is contained in the one used to define $[m_y]_k$.

In the opening example, $[c_1]_2\wedge[c_2]_2=c_0$ but $[c_0]_2$ is the identity. In fact, the same discrepancy occurs at width three. Starting with all four inputs, we may use $ab\to z$ in Book I or $cd\to z$ in Book II. Every common rule with at most three premises already has its conclusion among its premises.

\[
\begin{array}{c|ccc}
   \text{input }S=\{a,b,c,d\} & [c_1]_2(S) & [c_2]_2(S) & [c_0]_3(S)\\\hline
   \text{new labels} & \{z\} & \{z\} & \varnothing
\end{array}
\]

\sub{A sharp family for two binary lists}
For $r\ge4$, use $r$ inputs and the output $z$. In the first list compute the conjunction of the first $r-2$ inputs by a binary chain ending at $z$. The $r-4$ intermediate labels are visible. The second list uses just the last two inputs to derive $z$. No intermediate label can be newly derived in both lists. From the $r$ inputs the common table must add $z$, but no proper subset of those inputs suffices. Thus width at least $r$ is necessary.

\key{For two lists of width at most two, \bk{27}{Proposition 2.5} gives the least alphabet size for common width $r\ge1$ as $r+1+\max(0,r-4)$. The chain uses exactly this many labels for $r\ge4$. Intermediates supplied as premises can only shorten the first conjunction.}

\foot{\textbf{Width conventions}\enspace The step from \bk{27}{common validity to uniform width} uses a fixed alphabet. On \atp{proof} we allow new labels but restrict their mathematical meanings.}

\head{score}{Can we detect a violation without counting it?}{05\quad OBSERVATION}
Suppose a hidden object has type $0,1$ or $2$. Only types $1$ and $2$ violate a rule. A lamp flashes with conditional probabilities $0,1/3,1$, respectively. Write $\pi_i$ for the type probabilities. The observer knows the exact flash probability $x$, and seeks the fraction $v$ of violating objects.
\[
             x=\pi_1/3+\pi_2,\qquad v=\pi_1+\pi_2 .
\]
The event $v=0$ is equivalent to $x=0$. At $x=1/3$, however, all objects might be of type 1, or a third of them might be of type 2 and the rest of type 0.

\sub{An exact ambiguity calculation}
At fixed $x$, solving for $\pi_1,\pi_2$ and requiring nonnegativity gives
\[
                   x\le v\le\min(3x,1).
\]
The largest possible gap is $2/3$. With a second conditionally independent flash on the same object, the double-flash probability is $y=\pi_1/9+\pi_2$. Elimination gives $v=4x-3y$. Drawing a fresh object between flashes would give $y=x^2$, which supplies no additional information.

\sub{What a score can do}
Let $M$ be a finite matrix whose columns are the conditional observation laws for the hidden types, and let $f$ indicate violation. Allow all probability vectors $\pi$. By \bk{29}{Theorem 2.6}, we can decide whether $f^\top\pi=0$ from $M\pi$ exactly when some score has expectation zero on nonviolators and strictly positive expectation on every violator. Recovering the value requires $f$ in the row space. In fact
\[
 \max_{M\pi=M\rho}|f^\top(\pi-\rho)|=2\min_w\|f-M^\top w\|_\infty.
\]
Here $\pi,\rho$ are probability vectors and $w$ assigns a real score to each observation. For the lamp, score darkness by $1/3$ and a flash by $4/3$. The conditional means are $1/3,2/3,4/3$. Each misses its target $0,1,1$ by $1/3$ in absolute value. The pair of mixtures at $x=1/3$ attains the resulting gap of $2/3$.

\foot{\textbf{Statistical scope}\enspace These are statements about exact laws. At finite sample sizes a long sequence of dark observations can also occur with $x>0$. For batch experiments with groups see \atp{batches}.}

\head{fields}{When do both counterexamples appear?}{06\quad ONE FINITE FIELD TOWER}
Return to the diamond on \atp{diamond}. Over $\mathbb F_q$, put each of the eight indispensable profiles of $c_3$ on its own rational point. Add two closed points of degree two carrying $acd,bcd$, and two of degree three carrying $abc,abd$. Form the disjoint union of their spectra. Each property is the union of the components on which it is true.

A point with residue field $\mathbb F_{q^d}$ contributes $d$ rational points over $\mathbb F_{q^m}$ when $d\mid m$, and none otherwise. All $d$ carry the same profile. The implications depend only on its presence.
\[
\begin{array}{c|cccc}
 \gcd(m,6)&1&2&3&6\\ \hline
 \text{point count}&8&12&14&18\\
 \text{distinct profiles}&8&10&10&12\\
 \text{closure}&c_3&c_1&c_2&c_0
\end{array}
\]
The rule $cd\to z$ first fails at degree two, and $ab\to z$ first fails at degree three. The geometric table is the closure over $\overline{\mathbb F}_q$. It equals $c_0$ because every profile occurs there. A single field first gives that table at degree six. Pooling the profiles seen at degrees two and three already suffices, since the resulting closure is $c_1\wedge c_2=c_0$.

\sub{A classification of entire sequences}
For constructible predicates on finite-type schemes, write $c(m)$ for the closure at degree $m$. By \bk{44}{Theorem 3.2} the possible sequences on a finite alphabet are exactly those satisfying both of the following conditions.
\begin{itemize}\setlength\itemsep{1pt}
\item If $m\mid n$, then $c(n)\le c(m)$.
\item For some positive integer $L$, all sufficiently late terms depend only on $\gcd(m,L)$.
\end{itemize}
Extension retains counterexamples. For the second assertion, Frobenius permutes a finite partition of each profile locus into geometrically irreducible pieces. Once the field is large enough, a fixed piece supplies a point. Conversely, even disjoint unions of smooth affine curves with clopen predicates suffice to realize the sequences.

\foot{\textbf{Volume II}\enspace For \bk{59}{Theorem 7.6}, fix $q$ and $D\ge2$. For affine systems defined by Boolean combinations of at most $s$ shared polynomial equations of degree at most $D$, the largest possible first detection degree is $2^{\Theta(s)}$ for one false implication and $2^{2^{\Theta(s)}}$ for the whole geometric table in one field.}

\head{frobenius}{Which symmetry controls all the degrees?}{07\quad ACROSS PRIMES}
Consider a scheme of finite type over $\mathbb Z$ with finitely many constructible predicates. We may inspect its implication table over each $\mathbb F_{p^m}$. The point count may vary considerably even when the implications are unchanged.

\key{By \bk{49}{Theorem 4.1} there is a finite Galois extension $L/\mathbb Q$ with group $G$ and a map $\Phi$ on conjugacy classes of cyclic subgroups such that
\[
      c_{\mathbb F_{p^m}}=\Phi([\langle\operatorname{Frob}_p^m\rangle]).
\]
A single finite exceptional set of primes works for every $m\ge1$. The map preserves order for containment up to conjugacy and pointwise inclusion of closures.}

\sub{A quadratic example}
Take the scheme $x^2+1=0$ and one label $u$ which is always false. For odd $p$, the implication $\varnothing\to u$ holds precisely when the equation has no point. At $p\equiv3\bmod 4$ this happens exactly at odd degrees. At $p\equiv1\bmod4$ the rule fails at every degree. The group of $\mathbb Q(\mathrm i)/\mathbb Q$ has two elements. Squaring the nonidentity Frobenius removes the obstruction.

\sub{How to prescribe a whole table}
Fix $L$ and an order-preserving $\Phi$. For a cyclic subgroup $H$, attach a copy of the orbit $G/H$ to each indispensable profile of $\Phi([H])$. A subgroup $D$ fixes a coset precisely when it is contained in the corresponding conjugate of $H$. Thus each profile visible at $D$ is closed for $\Phi([D])$. All its indispensable profiles occur by taking $H=D$. The nested-family argument on \atp{diamond} proves equality. Finite Galois sets give finite \'etale schemes after removing finitely many primes.

The next question asks how much more can be learned if we record the number of fixed points, possibly only modulo a prime.

\foot{\textbf{From existence to observations}\enspace See \bk{49}{the classification} and \bk{50}{its converse}. The size of a fixed set and the existence of a fixed point have different behavior under reduction of the count.}

\head{observe}{What does a residue remember?}{08\quad FIXED POINTS AND MODULAR COUNTS}
Suppose a finite group $G$ controls the arithmetic tests. For a finite $G$-set $X$ the \emph{mark} at $H\le G$ is $m_X(H)=|X^H|$, the number of points fixed by every element of $H$. At a good prime a finite \'etale point count reads such a mark at the cyclic group generated by the relevant Frobenius power. We may choose $X$ in advance, but the observer reports only the count modulo a prime $\ell$.

\sub{A loss that survives every choice of action}
For cyclic $H$, write $H_{\ell'}$ for its subgroup of order prime to $\ell$ and index a power of $\ell$. The quotient $H/H_{\ell'}$ acts on $X^{H_{\ell'}}$. Each orbit of size greater than one contributes a multiple of $\ell$. Hence
\[
                  m_X(H)\equiv m_X(H_{\ell'})\pmod\ell .
\]
For example, in a cyclic group of order six, even all parity observations together identify at most two classes of inputs. The subgroups of orders one and two agree, as do those of orders three and six.

\sub{Why there is no further loss}
For each conjugacy class of prime-to-$\ell$ cyclic subgroups choose a representative $J$. Take a Sylow $\ell$-subgroup $P_J$ of its normalizer and put $S_J=JP_J$. In the action on $G/S_J$, a prime-to-$\ell$ cyclic $I$ fixes a coset only if some conjugate of $I$ lies in $J$. Indeed $S_J/J$ is an $\ell$-group. At $I=J$ the mark is $[N_G(J):S_J]$, a unit modulo $\ell$.

Ordering by size thus gives a triangular matrix with invertible diagonal. Solve for any prescribed residues on the representatives, and use zero to $\ell-1$ copies of each orbit to realize the coefficients.

\key{A state on cyclic classes is recoverable precisely when deleting the $\ell$-part preserves it. For $r$ distinct states the minimum number of counts is then $\lceil\log_\ell r\rceil$. Encode the states in base $\ell$ and realize each digit separately.}

\foot{\textbf{Volume III}\enspace \bk{113}{Theorem 17.1} and \bk{114}{Theorem 17.2}. The triangular construction uses classical modular mark theory. All observers here act through the specified group.}

\head{actions}{Can exact counts still miss a rule?}{09\quad COMMON FIXED POINTS}
Let the properties of points of $X$ be invariant under $G$. A rule $R$ has a $G$-set $C_R$ of counterexamples. In the environment $H$ only the points fixed by $H$ are available, so the rule is valid exactly when $m_{C_R}(H)=0$. Suppose we know the entire integer count for every cyclic $H$.

\sub{Two actions on the same number of points}
Let $G$ be the additive group of $\mathbb F_p^2$, for any prime $p$. For each line $L$ through zero take the translation action on $G/L$. Compare their disjoint union with a regular orbit and $p$ fixed points,
\[
 X=\coprod_{L}G/L,\qquad Y=G\sqcup\{u_1,\ldots,u_p\}.
\]
A nonzero vector belongs to exactly one line. It fixes all $p$ cosets in that summand of $X$ and precisely the $p$ extra points in $Y$. Two independent vectors require a common fixed point in order to witness failure at $G$.
\[
\begin{array}{c|ccc}
 H & 0 & \text{any line} & G\\ \hline
 m_X(H)&p(p+1)&p&0\\
 m_Y(H)&p(p+1)&p&p
\end{array}
\]
Take one property false everywhere. At $G$ it follows from the empty premise on $X$ by vacuity, but fails on $Y$. The difference is invisible to all cyclic counts.

\sub{How small can the first failure be?}
At $p=2$ both actions have six points. No smaller example exists for any finite group. If we record only whether the counts vanish, failure is possible on five points. The natural action of $S_3$ on three letters together with its action on the two cosets of $A_3$ has a fixed point for every single element, yet none for the group. Compare five fixed points.

\foot{\textbf{Volume IV}\enspace \bk{321}{Section 79} and \bk{322}{Theorem 79.1}. The thresholds apply to each counterexample set. With all subgroups generated by fewer than $d$ elements observed, the first possible failure for counts is $\prod_{i=0}^{d-1}(1+2^i)$ for $d\ge2$.}

\head{batches}{What changes when draws share a subgroup?}{10\quad TWO EXPERIMENTS}
First fix an unknown subgroup $H$ of a known finite group $G$. For $t\ge1$ draw $t$ independent uniform elements of $H$ and let $K$ be the subgroup they generate. Ask whether the tuple fixes a common point of $G/L$. The probability is
\[
 \Pr\bigl((G/L)^K\ne\varnothing\bigr)
       =\sum_{[J]\preceq[L]}\Pr([K]=[J]),
\]
where $[J]\preceq[L]$ means some conjugate of $J$ lies in $L$. Subtraction in increasing order of subgroup size recovers the distribution of $[K]$. The mass at the trivial group is $|H|^{-t}$. Once $t$ is at least the minimum number of generators of $H$, the class of $H$ occurs and is the only class of order $|H|$ in the support.

\sub{Now choose the subgroup afresh for each batch}
Draw a random subgroup $C$ and report the actual labelled $t$-tuple of independent uniform draws from $C$. One way to produce such a law from a nonempty $G$-set $X$ is to choose $x$ with probability proportional to $|G_x|^t$ and set $C=G_x$, its stabilizer. Each possible tuple $\mathbf g$ then has probability
\[
 \sum_{x\in X^{\langle\mathbf g\rangle}}
 \frac{|G_x|^t}{\sum_{y\in X}|G_y|^t}\,\frac1{|G_x|^t}
 =\frac{m_X(\langle\mathbf g\rangle)}{\sum_{y\in X}|G_y|^t}.
\]
At $t=1$ this chooses an orbit uniformly, then a point uniformly within it. Indeed each orbit contributes exactly $|G|$ to the denominator by orbit--stabilizer. The two actions on \atp{actions} give identical one-draw laws. In the first, $C$ is a uniform line. In the second, $C$ is zero with probability $1/(p+1)$ and $G$ otherwise.

\key{Keep these two mixing laws fixed and draw twice from the same $C$. Under the first law the two vectors are always linearly dependent. Under the second they are linearly independent with probability $\frac{p}{p+1}(1-p^{-2})(1-p^{-1})$.}

\foot{\textbf{Volumes III and V}\enspace \bk{285}{Theorem 43.1} and \bk{601}{Section 106}. The weighting by stabilizer size connects the two calculations. Separate observations at different primes do not supply a shared tuple.}

\head{inversion}{Which averages can a batch determine?}{11\quad INVERSION ON SUBGROUPS}
Fix the labelled experiment. The mixing law $\pi$ is arbitrary on the actual subgroups of $G$. Each batch draws a new $C$ from $\pi$. We are given the exact probability law of a single batch of length $t\ge1$. For which functions $f$ does this determine $\mathbb E_\pi f(C)$ for every $\pi$?

A tuple generating $K$ has probability $\sum_{C\ge K}\pi(C)|C|^{-t}$. Given $K$, all its generating tuples are equally likely. Thus an unbiased score can be averaged over those tuples without changing its expectation. Let $h_t(K)$ count them. Unbiasedness of a score $w(K)$ at every fixed $C$ requires
\[
                  |C|^t f(C)=\sum_{K\le C} h_t(K)w(K).
\]

\sub{Missing rows become explicit equations}
Write $\mu$ for the M\"obius function of the subgroup lattice. Inverting at every $K$ gives
\[
 A_{t,f}(K)=\sum_{J\le K}\mu(J,K)|J|^t f(J)
                  =h_t(K)w(K).
\]
Where $h_t(K)>0$ this determines $w(K)$. Everywhere else it imposes $A_{t,f}(K)=0$. These vanishing conditions are necessary even for a nonlinear method of extracting the average. Indeed, any vector in the kernel of the observation matrix has total mass zero. Normalizing its two signs gives matching laws, so an identifiable $f$ annihilates the kernel and belongs to the row space.

\key{Consequently the entire mixing law is identifiable precisely when every subgroup of $G$ can be generated by $t$ elements. An omitted subgroup $K$ already defeats recovery of its own mass, since $f(C)=\mathbf 1_{\{C=K\}}$ gives $A_{t,f}(K)=|K|^t$.}

\sub{From identification to estimation}
For $U\le G$ and $b_U=\Pr(C\le U)$ the monograph proves a further uniform bound. Whenever $b_U$ is identifiable, its unique unbiased score on generated subgroups takes values in $[-1,1]$. A score may need negative values even for a probability.

\foot{\textbf{Volume V}\enspace \bk{602}{Theorem 106.2} gives the inversion. \bk{740}{Theorem 179.1} proves bounded recovery for containment and the sharp uniform factor two in total variation.}

\head{hyperplane}{What can the exact law of pairs decide?}{12\quad TRUTH AND VIOLATION MASS}
Let $G=\mathbb F_p^{s+1}$ and let $H$ be a hyperplane of dimension $s\ge1$. The premise is $C\le H$ and the conclusion is $C=0$. Write $v=\Pr(0<C\le H)$. The rule holds on the support of $\pi$ precisely when $v=0$.

\sub{The exact pair law suffices for truth}
For any linear form $\alpha$ and a uniform draw $x$ in $C$, the conditional mean of $\exp(2\pi\mathrm i\alpha(x)/p)$ is one if $\alpha$ vanishes on $C$, zero otherwise. Multiplying characters of the two independent draws gives the containment probability for the intersection of two kernels after taking expectation. Hence we know $b_H$ and every $b_J$ for hyperplanes $J$ of $H$.

\[
 v=0\quad\Longleftrightarrow\quad b_H=b_J
                \quad\text{for all hyperplanes }J<H .
\]
Indeed every nonzero subspace in $H$ escapes at least one such $J$. The one-draw law cannot decide this. Apply the two mixing laws on \atp{batches} to the experiment inside a plane meeting $H$ in a line. Under the uniform line law $v=1/(p+1)$, whereas the mixture on zero and the plane gives $v=0$.

\sub{Why the numerical threshold grows}
Since $b_H$ is known at one draw, computing $v=b_H-b_0$ is equivalent to computing the mass at zero. For $f(C)=\mathbf 1_{\{C=0\}}$ the transform at $G$ from \atp{inversion} is
\[
 A_{t,f}(G)=\mu(0,G)=(-1)^{s+1}p^{\binom{s+1}{2}}\ne0 .
\]
The last equality is the subspace lattice formula for the M\"obius function. The row at $G$ first appears at $t=s+1$, when every subgroup can also be generated. Thus the exact thresholds are two for truth and $s+1$ for value.

\key{Take $s=3$. Two observations from the same subgroup per batch let us decide whether violations occur, even though a batch of three still need not determine their frequency. Four observations per batch recover the entire mixing law. These statements assume the exact batch distribution.}

\foot{\textbf{Volume V}\enspace This hyperplane case of \bk{763}{Corollary 339.6} uses only two visible properties. For general codimension $a\ge1$ and $\dim H=s\ge1$ the two thresholds are $a+1$ and $a+s$.}

\head{decisions}{When does a decision form a closure?}{13\quad INTERSECTIONS OF CONCLUSIONS}
Fix a subgroup $A$ and vary the conclusion $C\le B$ with $B\le A$. At a given batch length call $B$ \emph{numerical} if the law determines the mass of $\{C\le A,\ C\nleq B\}$ for every mixture. Call it \emph{decidable} if the law determines whether this mass vanishes. Let $\mathcal V$ and $\mathcal T$ be the corresponding lists.

If a conclusion is the intersection of numerical heads, test their violation masses separately. All must vanish for the intersection to hold. The question is whether these separate tests exhaust the possible decisions.

\sub{The converse at a critical length}
Let $A$ be central elementary abelian in a finite $p$-group $G$. Let $r$ be the largest dimension of an elementary abelian subgroup of $G/A$. At length $r$ one has
\[
                 \mathcal T=\left\{\bigcap_{B\in\mathcal B} B:
                                        \mathcal B\subseteq\mathcal V\right\},
                 \qquad \bigcap\varnothing=A .
\]
Moreover, fixing $p$ and $\dim A\ge1$, one can realize \emph{any} family $\mathcal V$ of subspaces of $A$ with $A\in\mathcal V$. The ambient extension changes, but the kernel, quotient and critical length can all be held fixed.

\key{For a two-dimensional $A$ prescribe $\mathcal V=\{A,L_1,L_2\}$ with $L_1,L_2$ distinct lines. The conclusion $C=0$ is decidable by intersection, yet its violation probability is undetermined. For any third line $L_3$, even the truth of $C\le A\Rightarrow C\le L_3$ is undecidable from this law.}

\sub{Why the distinction matters for proof}
The intersections here describe which decisions follow from an observation law. A different task starts once the visible implications have been identified. How many premises, auxiliary properties and distinct rules are needed to derive them under a specified interpretation of the auxiliary names?

\foot{\textbf{Volume V}\enspace See \bk{776}{Corollary 343.3}, \bk{781}{Theorem 344.3} and \bk{781}{Corollary 344.4}. A length of zero records only total mass. Finite samples need further assumptions, as illustrated by the rare-violation example on \bk{760}{p.~760}.}

\head{proof}{What may a new name mean?}{14\quad FROM CONSEQUENCES TO RULES}
Suppose we know the visible closure $c$. How much does it cost to generate it? A definite Horn rule $U\to v$ adds its head $v$ once all labels in its body $U$ are available. Start from visible inputs alone and apply rules until nothing changes. On each input $S$ the visible output must be $c(S)$. Each rule must also be true of every object, including rules that use auxiliary names.

The width is the maximum body size. Let $A$ count auxiliary names, $B$ distinct bodies and $R$ individual rules. For instance, two rules with the same premises and different conclusions cost one body and two rules.

\sub{A rule list that forces high degree}
Over any field $K$, take $m\ge3$ coordinates. The visible tests are
\[
 P_i=[x_i=0]\quad (1\le i\le m),\qquad T=[x_1=\cdots=x_m].
\]
Allow auxiliary definitions by finite systems of polynomial equations of degree at most $D$ in these same coordinates. Consider the rules
\[
 P_i\longrightarrow H,\qquad \{H,T\}\longrightarrow P_i
 \quad(1\le i\le m).
\]
The first group of rules forces $H$ to contain all the coordinate hyperplanes. The second excludes the all-ones point. The equation $x_1\cdots x_m=0$ works.

\key{Every polynomial of degree below $m$ vanishing on those hyperplanes also vanishes at the all-ones point. Indeed, for such a polynomial $f$,
\[
 \sum_{\epsilon\in\{0,1\}^m}(-1)^{m-\sum_i\epsilon_i}f(\epsilon)=0
\]
since each monomial omits a variable. Only the all-ones term could survive. Thus even arbitrarily many lower-degree equations cannot define this $H$.}

\foot{\textbf{Prescribed rules}\enspace See \bk{988}{the diagonal example in \S68.1}. To complete this list, conjoin the $P_i$ along a binary tree to produce $T$. The degree bound concerns the displayed rules. We change them on \atp{redesign}.}

\head{hull}{Can a whole list be interpreted at once?}{15\quad LEAST AUXILIARY TRUTH SETS}
A \emph{rule skeleton} specifies the labels and the rules, leaving the auxiliary definitions open. Forward chaining already determines the output on every input. A separate question is whether all the rules can be sound under a single assignment of meanings.

\sub{Closing a set of forced points}
For $x\in K^m$ let $\nu_D(x)$ list its monomials through degree $D$, including $1$. The smallest set definable by simultaneous equations of these degrees and containing $X$ is
\[
 C_D(X)=\{x:\nu_D(x)\in\operatorname{span}_K\{\nu_D(y):y\in X\}\}.
\]
Indeed, equations vanishing on $X$ correspond to linear functionals annihilating the displayed span. The constant coordinate gives $C_D(\varnothing)=\varnothing$. No assumption about the size of the field is needed.

\sub{Allowing feedback}
Keep visible truth sets fixed and start each auxiliary set $X_z$ empty. For every auxiliary $z$ update simultaneously by
\[
 X_z\longleftarrow C_D\left(X_z\ \cup\
             \bigcup_{U\to z}\ \bigcap_{w\in U}X_w\right).
\]
An empty body denotes the whole space. Every strict enlargement increases the dimension of a monomial span. With $A$ auxiliary names there can be at most $A\binom{m+D}{D}$ strict rounds.

\key{Every sound interpretation contains every iterate, by induction. At stabilization all rules with auxiliary heads hold. Check the visible heads now. If a rule fails, enlarging its premises preserves the counterexample. If all pass, the stabilized sets give a sound interpretation.}

\sub{Why a change of field can matter}
For a list of linear forms with integer coefficients, failure of a fixed rule list has a finite witness. Unroll the forced sets, keeping only enough evaluation vectors to certify each span membership. All these witnesses persist under field extension. Thus an infeasible list stays infeasible, while a previously sound list may acquire a counterexample.

\foot{\textbf{Volume VI}\enspace \bk{987}{Theorem 68.1} and \bk{988}{its proof}. Membership in each span needs at most $\binom{m+D}{D}$ evaluation vectors. The one-way implication becomes an equivalence for linear auxiliary equations by \bk{989}{Theorem 68.2}.}

\head{redesign}{What changes if we rewrite the rules?}{16\quad OPTIMIZATION AT FIXED WIDTH}
Return to the coordinate hyperplanes and diagonal on \atp{proof}. Permit at most $k\ge2$ premises per rule. Define $s=\lceil(m-1)/(k-1)\rceil$. The minimum auxiliary count and minimum rule count are attained together, already with simultaneous linear equations,
\[
                      A_{\min}=s-1,\qquad R_{\min}=s+m .
\]

\sub{Why every proof must pay}
Starting with all $P_i$, trace the first derivation of $T$ backwards, keeping one producing rule for each needed new label. Every $P_i$ must occur. Otherwise the vector with just coordinate $i$ nonzero would satisfy the retained inputs and violate $T$.

If the trace contains $j$ rules, its underlying connected graph has $m+j$ vertices and at most $kj$ edges. Hence $kj\ge m+j-1$, so $j\ge s$. Only the last new label is visible. Moreover each $P_i$ needs a separate output rule, since $T$ together with any other $P_\ell$ forces $P_i$.

\sub{A matching construction}
Combine the $m$ inputs in a tree of $s$ internal nodes. Merge $k$ inputs at a time, with a smaller final group if necessary. Each intermediate name denotes the simultaneous vanishing of the coordinates below it. Use $T$ as the final head. Add the cyclic rules
\[
               \{T,P_i\}\longrightarrow P_{i+1},\qquad P_{m+1}=P_1 .
\]
These exhaust the possible new consequences. Without $T$, any proper subset of the planes admits a vector with any one unlisted coordinate nonzero and all others zero. With $T$ alone, the all-ones point excludes every plane.

\key{For $m=5$ and $k=3$, take $H'=[x_1=x_2=x_3=0]$. Use $P_1P_2P_3\to H'$ and $H'P_4P_5\to T$, then five cyclic rules. This replaces the degree-five definition of $H$ by three linear equations for a different auxiliary.}

\foot{\textbf{An exact comparison}\enspace \bk{988}{\S68.1}--\bk{989}{p.~989}. The optimization ranges over the rules and their interpretations together. Minimizing the degree for a prescribed rule list is a separate problem.}

\head{gains}{Can identical closures have different costs?}{17\quad TWO REPRESENTATIONS OF A CYCLE}
Place $r\ge3$ variables on a cycle. At each position offer $b\ge2$ visible labels, with distinct nonzero gains $g_{i,a}$ at that position,
\[
 e_{i,a}=[x_i=g_{i,a}x_{i+1}],\qquad
 x_{r+1}=x_1,\qquad 1\le a\le b .
\]
A \emph{transversal} selects one label at each position. Assume the product of the gains in every transversal differs from one.

\sub{What the visible labels see}
A transversal forces all coordinates to vanish. Two different labels at one position force both endpoints to vanish, and zero propagates along supplied edges. Each remaining component is a path with one free parameter, possibly just an isolated vertex. A new edge is forced precisely when both endpoints are forced zero. Indeed, on a free path another parallel edge conflicts with the given ratio, and a closing edge would make the full product one. Distinct free parameters can vary independently.

\sub{What intermediate steps can reuse}
Work over a rational function field over $\mathbb Q$ with $rb$ independent indeterminates. Compare gains $g_{i,a}=2^a$ with gains given by those indeterminates. Both lists have the closure just computed. They even have identical visible profiles, because finitely many proper subspaces cannot cover a vector space over an infinite field.

For powers of two, a path of length $j$ gives
\[
                x_i=2^h x_{i+j},\qquad j\le h\le bj.
\]
There are only $(b-1)j+1$ exponents for $b^j$ paths at a fixed start. Extending these equations one edge at a time, together with the zero deductions above, gives a polynomial number of binary rules.

\key{For $b=2$ and three consecutive edges on a longer cycle, eight words give just four products, $2^3,2^4,2^5,2^6$. A rule can reuse one equation for the three words of total exponent four. Independent gains give eight products.}

\foot{\textbf{Volumes VI and VII}\enspace See \bk{966}{Lemma 60.2 and Proposition 60.3}. For independent gains all the path products at a fixed start and length differ. To prove a lower bound one must exclude cheaper proofs using entirely different equations.}

\head{threshold}{How much can one degree save?}{18\quad A SHARP THRESHOLD FOR GENERIC GAINS}
For the independent gains of \atp{gains}, fix $b$, let $r$ grow and bound the width by $k$. With simultaneous equations of degree at most $b-1$, a sound system that derives even one new visible label on a fraction $\eta>0$ of the $b^r$ transversals satisfies
\[
 B\ge c_b\eta\exp(c'_b r),\qquad
 A\ge c_b\eta\exp(c'_b r/k)\quad (2\le k<r)
\]
for constants $c_b,c'_b>0$. The body bound holds at arbitrary width. Complete inference requires $\eta=1$.

\sub{Where the exponential estimate enters}
Deleting edge $i$ from a transversal $S$ leaves a solution line $L_i(S)$. Measure dependence on the edges by
\[
 J_z(S)=\{i:z\text{ fails at some point of }L_i(S)\}.
\]
Supplied labels have singleton supports. Every other visible label has full support. By soundness, a head's support lies in the union of its premises' supports.

For $r\ge4$ put $u=\lfloor r/4\rfloor$. At the first step exceeding $u$, each premise has support at most $u$. In any fixed ordering of that body some prefix therefore has union size in $(u,2u]$. Cutting the cycle at a random edge reduces the estimate to a path. \bk{1498}{Estimate (1059)} bounds the probability of such a prefix for each fixed body by $C_b\exp(-c'_b r)$. Summing over bodies proves the first bound.

\sub{The matching degree}
At degree $b$, introduce one name per position for
\[
                      \prod_{a=1}^b(x_i-g_{i,a}x_{i+1})=0.
\]
Each edge implies its position label. Conjoin the $r$ position labels in a binary chain, retaining all equations at each stage. Its final label forces every coordinate to be zero. Two edges at one position force zero at both ends. Propagate zero along supplied edges, then derive every edge with two zero endpoints. This gives $O(rb^2+r)$ binary rules.

\key{For $b=2$ this is a change from linear to quadratic auxiliary equations. At binary width, the rule count drops from exponential in the cycle length to linear, with every visible equation unchanged.}

\foot{\textbf{Sharpness}\enspace \bk{1497}{Theorem 291.1}, \bk{1498}{estimate (1059)}, \bk{1498}{Corollary 291.2} (\bk{1499}{continued}) and \bk{971}{Theorem 62.4}. The lower bound concerns generic gains. The degree-$b$ construction uses only the product exclusion and distinct nonzero gains.}

\head{roots}{Can a field extension raise the cost?}{19\quad ARITHMETIC IN THE OPTIMAL COST}
Take a list $L$ of linear forms. The visible labels assert that the individual forms vanish. Their closure depends only on the ranks of sublists. Write $A_{k,h}(L,K)$ for the least number of auxiliary names in a sound, complete proof over $K$, with at most $k$ premises per rule and simultaneous equations of degree at most $h$ per name.

\key{\textbf{\bk{1738}{Theorem 354.1}.} Fix integers $k\ge3$, $N\ge2$ and a polynomial $f\in\mathbb Q[T]$ of degree $d\ge2$ with no rational root. Fix an integer $D\ge d$. There exists a list of integral forms defining a simple connected matroid of rank $k+1$ with constant visible ranks in characteristic zero and outside finitely many positive characteristics. For every field $K$ in this range,
\[
 A_{k,h}(L,K)=1+\mathbf1_{\{f\text{ has a root in }K\}}\quad(d\le h\le D),
 \qquad A_{k,h}(L,K)\ge N\quad(1\le h<d).
\]}

The rank is the first possible one. At rank at most $k$ a basis of any given input fits into one body. Include the implications from each such basis to each visible form in its span.

\sub{A rank-four example}
Set $f(T)=T^2-2$, $k=3$, $D=4$ and $N=10$. For the rank-four list supplied by the theorem the same visible ranks give
\[
\begin{array}{c|ccc}
 K & h=1 & 2\le h\le4 & \text{root of } f\\\hline
 \mathbb Q &\ge10&1&\text{no}\\
 \mathbb Q(\sqrt2)&\ge10&2&\text{yes}
\end{array}
\]
The extension adds coefficients for auxiliary equations. It also adds points against which every rule must be tested. In degree one the optimum is invariant under extension by \bk{989}{Theorem 68.2}.

\sub{Why a rank computation cannot detect this change}
Every minor with rational entries keeps its zero or nonzero status after extension. The obstruction to a single name comes from new solutions of a nonlinear equation. The next page locates that equation on a two-dimensional subspace.

\foot{\textbf{Volume VIII}\enspace \bk{1738}{Theorem 354.1}. The exceptional primes and the list may depend on all the chosen parameters. At good primes $f$ is read after reduction. The formula for $d\le h\le D$ makes no assertion for $h>D$.}

\head{obstruction}{Why does a root cost an extra name?}{20\quad RULING OUT EVERY ONE-NAME PROOF}
The construction in \bk{1738}{Theorem 354.1} uses many bases $H_i=\{w\}\cup T_i$, with $|T_i|=k$, sharing the coordinate form $w$. Each proper subset of $H_i$ is closed, but $H_i$ forces outside labels. A completion of the configuration handles the other inputs by visible rules. Each $H_i$ therefore needs an auxiliary before its first new visible deduction.

\sub{How a root intervenes}
Use coordinates $x,y,z,w$ and $k-3$ further coordinates. Put
\[
 P(x,y)=y^df(x/y),\qquad F=P+w^{d-1}z,\qquad W=\ker w .
\]
Here $P$ denotes the homogenized polynomial. The forms in $T_i$ cut out a line on $F=0$, so they can produce $Z=[F=0]$. On $W$, retaining any $k-2$ forms of $T_i$ leaves a plane projecting isomorphically onto $(x,y)$. If $f$ has no root in $K$, then $P=0$ forces the origin there. This uses $Z$, the label $w$ and $k-2$ forms.

With a root, instead derive $Y=[F=w=0]$ from $Z,w$. Now $Y$ and $k-1$ forms suffice. The remaining line was chosen to avoid $P=0$ away from zero.

\sub{Why another definition cannot save the name}
Suppose one auxiliary suffices. On each $H_i$ enlarge its first producing body to $k$ premises. Their common zero set is a line that the auxiliary must contain. If sufficiently many of the chosen lines lie in $W$, interpolation forces the auxiliary to contain all of $W$. Then $w$ can replace it in the first new visible deduction. This contradicts closedness of every proper subset of $H_i$.

Otherwise sufficiently many lines come from entire sets $T_i$. Interpolation now forces the auxiliary to contain $F=0$. Choose such a block. If a first outside conclusion omits $w$ from its premises, a nonzero point of the line cut out by $T_i$ refutes it. If the premises include $w$ and the auxiliary, at most $k-2$ other forms occur. Enlarge these to any $k-2$ forms of $T_i$ containing them. A root lifts to the resulting plane and violates the conclusion even with these extra premises.

\key{For $f(T)=T^2-2$ the plane test is $x^2-2y^2=0$. Over $\mathbb Q$ it has only the origin. Over $\mathbb Q(\sqrt2)$ the vector $(\sqrt2,1)$ lifts to a nonzero point in that plane and defeats the same deduction.}

\foot{\textbf{Proof outline}\enspace \bk{1738}{The construction} and \bk{1739}{the interpolation and exclusion conditions}. On each relevant plane the kernel of every possible outside head projects to a line avoiding all projective roots. This uniform exclusion survives reduction at good primes.}

\head{selection}{Does knowing the optimum give a proof?}{21\quad SELECTION AND OPEN QUESTIONS}
For a fixed budget and alphabet let $L_e$ be the set of complete rule lists admitting a sound interpretation in model $e$. A nonempty fibre $F$ consists of all models with the same record. The record decides feasibility exactly when the $L_e$ on $F$ are all empty or all nonempty. A single proof can be selected for the entire fibre exactly when
\[
                  \bigcap_{e\in F} L_e\ne\varnothing .
\]
This is \bk{1705}{Proposition VIII.1}. A list chosen from the record is constant throughout the fibre. The interpretations of its auxiliary labels may still vary.

\sub{A calculation with a hidden pair}
Let $X$ consist of $k+1$ inputs, $k\ge2$. Take as objects all subsets of $X\cup\{z\}$ satisfying $X\to z$. A model is indexed by a pair $J\subset X$. Its only permitted auxiliary meaning is the conjunction of that pair. At width $k$, one new name $h$ and two rules suffice,
\[
             J\to h,\qquad \{h\}\cup(X\setminus J)\to z .
\]
Both costs are minimal. No visible body of size at most $k$ forces $z$ from the inputs. An intermediate and a final step are therefore necessary.

\key{Even with unlimited rules and one name, a list working for one pair cannot serve any other. The observer must distinguish all $\binom{k+1}{2}$ pairs to choose a proof.}

Indeed, start with $X$ and inspect the first rule adding $z$. Its body must include $h$ and at most $k-1$ inputs $S$. Soundness forces $S\cup J=X$, since otherwise that proper subset itself is a counterexample. Hence $S=X\setminus J$, which recovers the hidden pair from the list.

\sub{Beyond this calculation}
Over $\mathbb F_7$, \bk{1071}{Theorem 187.22} gives exponentially many realizations of a single simple 3-connected matroid, inequivalent even after relabelling, with identical attainable $(A,B,R)$ budgets in degree one. Can this hold simultaneously for all degrees, widths, bounds on rules per head and field extensions (\bk{1772}{Question 190.2})?

For the coset cycles of \bk{1432}{Theorem 283.4} with visible coordinate axes, \bk{1540}{Theorem 299.13} bounds the saving in names below $b(r-2)$ by $o(r)$ for linear proofs of width two with $b$ fixed. The exact tradeoff with the number of bodies remains open (\bk{1467}{Question 285.6}).

\foot{\textbf{Status}\enspace The hidden-pair calculation extends the \bk{1706}{three-input example}. See the \bk{1776}{conclusion} and \bk{1782}{question register} for the scope of the partial results.}

\head{atlas}{Where to find the proofs}{22\quad SOURCE GUIDE}
The \href{\site}{edition page} links to the \bk{1}{collected book} of 1,813 pages and eight separately paginated volumes. The first column links to the introduction of each volume. Result numbers open the relevant pages of the collected book. The last column returns to the discussion in this survey. Section ranges can overlap across volumes.

\begingroup\smalltab\renewcommand{\arraystretch}{1.42}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{.34\linewidth}Yl@{}}
\toprule
\textbf{Vol.}&\textbf{Subject}&\textbf{Selected entry points}&\textbf{Survey}\\\midrule
\vol{01}{3}{I}&Foundations of structural dependency&\bk{25}{2.2}, \bk{26}{2.4}, \bk{27}{2.5}, \bk{29}{2.6}&\pg{profiles}{3}--\pg{score}{6}\\
\vol{02}{3}{II}&Arithmetic classification and universality&\bk{44}{3.2}, \bk{49}{4.1}, \bk{59}{7.6}&\pg{fields}{7}--\pg{frobenius}{8}\\
\vol{03}{3}{III}&Arithmetic observation and reconstruction&\bk{113}{17.1}, \bk{114}{17.2}, \bk{285}{43.1}&\pg{observe}{9}, \pg{batches}{11}\\
\vol{04}{3}{IV}&Group actions and modular recovery&\bk{322}{79.1}, \bk{554}{159.5}, \bk{590}{178.5}&\pg{actions}{10}\\
\vol{05}{3}{V}&Random subgroups and statistical recovery&\bk{602}{106.2}, \bk{740}{179.1}, \bk{763}{339.6}, \bk{781}{344.3}&\pg{batches}{11}--\pg{decisions}{14}\\
\vol{06}{3}{VI}&Horn proofs and auxiliary predicates&\bk{987}{68.1}, \bk{989}{68.2}, \bk{1029}{172.1}&\pg{proof}{15}--\pg{gains}{18}\\
\vol{07}{3}{VII}&Structural inference and extremal complexity&\bk{1212}{191.3}, \bk{1497}{291.1}, \bk{1498}{291.2}&\pg{gains}{18}--\pg{threshold}{19}\\
\vol{08}{3}{VIII}&Inverse problems and open questions&\bk{1705}{VIII.1}, \bk{1738}{354.1}, \bk{1772}{190.2}&\pg{roots}{20}--\pg{selection}{22}\\
\bottomrule
\end{tabularx}\par\endgroup

\sub{Three further routes}
\textbf{Changing the observer.} On \atp{observe} the group is fixed. If the experiment may pass to a finite group mapping onto it, even the question of joint recovery from residues changes. See \bk{590}{Theorem 178.5} for the internal test with several prime factors. An abstract finite cover need not give a prescribed arithmetic realization.

\textbf{Recovering coordinates.} \bk{1029}{Theorem 172.1} compares paired observations on a labelled code with recovery up to diagonal change. It asks for more than the closure and keeps the labels.

\textbf{Tracing a paper.} The \bk{1777}{concordance} compares the fifteen companion studies with numbered results in the monograph. For the arithmetic cost phenomenon on \atp{roots}, consult the hypotheses of the book's \bk{1738}{Theorem 354.1} when going beyond the quadratic example.

\foot{\textbf{Navigation}\enspace See the \ov{17}{twenty-eight results} in the theory overview, the \gd{2}{contents and reading guide} for volume pages, and the book's \bk{1794}{proof notes}. If a viewer ignores the page in a link, search for the indicated result number.}

\head{references}{Related work and references}{23\quad LITERATURE AND SCOPE}
\sub{What is being optimized?}
\textbf{Implications.} Implication bases \cite{GD,ANR} describe how to generate a closure and order its rules. Work on key Horn functions \cite{Horn} compares several measures of the size of a representation. Two constraints enter here. On \atp{width} one list must be sound across several models. On \atp{hull} even the interpretation of an intermediate label is constrained by the geometry.

\textbf{Arithmetic.} For a geometrically irreducible piece of positive dimension, Lang--Weil \cite{LW} supplies points over sufficiently large finite extensions of its field of definition. The finite-field argument also needs a disjoint partition. Without it a point at the intersection of two conjugate components might be rational even when neither component is fixed.

\textbf{Counting.} The modular theory of permutation actions \cite{Jac} explains why the prime-to-$\ell$ part enters on \atp{observe}. For mixtures the observer needs a further choice. Drawing several elements from a single hidden subgroup preserves joint information. Independent selections of the hidden subgroup before each draw lose that information.

The common question is which distinctions an observation must preserve for a specified task. The hidden pair on \atp{selection} is invisible in the table and in the minimum cost, yet a single final rule reveals it.

\sub{References}
\begingroup\fontsize{10.3}{12.65}\selectfont
\renewcommand{\section}[2]{}
\endgroup

\foot{\textbf{Preparation and scope}\enspace OpenAI ChatGPT assisted with the exposition, examples, proof sketches, literature checks and \LaTeX{} source. Python checks covered all four closure tables and the finite-field profile counts through degree 49. The survey reports selected results of \cite{Book}. These checks do not establish all proofs in the eight volumes.}
\label{lastpage}
\end{document}